\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[hmargin=26mm,vmargin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\rk}{\operatorname{rank}}
\newcommand{\res}{\operatorname{res}}
\newcommand{\codim}{\operatorname{codim}}
\title{How many invariant classes fail to lift?\\Restriction in degree one with a fixed cyclic action}
\author{An Ju}
\date{January 2, 2027\\\small AI-generated mathematical manuscript; independently AI-checked, not human peer-reviewed}
\begin{document}
\maketitle

\begin{abstract}
For a direct product of two nontrivial cyclic $p$-groups over a
field of characteristic $p$, fix the representation of the second
factor. Vary the commuting action of the first. We determine the
entire range of dimensions of the cokernel of restriction in degree
one to the invariant classes on the first factor. The maximum equals
the number of full Jordan blocks of the second factor, except for
two involutions, when one needs two such blocks per missing
dimension. We give a loss formula and describe the modules
achieving the dimension bound without remainder. In the exceptional
case maximal loss with no remainder forces a unique module type;
in the other cases
even an arbitrary invertible matrix up to similarity can occur.
\end{abstract}

\section{The fixed-action problem}
Let $k$ be any field of characteristic $p>0$, let $r,s$ be positive
powers of $p$ with $r,s\ge2$, and put
$P=C_r=\langle x\rangle$, $Q=C_s=\langle y\rangle$.
On an $n$-dimensional $k$-space $M$, write $x=1+N$, $y=1+T$ for
the actions. Thus
\[
 N^r=T^s=0,\qquad NT=TN.
\]
These conditions are also sufficient; the actions need not be faithful.
Throughout, $P$ is the factor to which we restrict. Define
\[
 D(N,T)=\dim_k\operatorname{coker}\big(
 H^1(P\times Q,M)\xrightarrow{\res} H^1(P,M)^Q\big).
\]
The codomain consists of \emph{invariant classes}, not arbitrary
classes and not a choice of invariant representatives.

\begin{theorem}\label{thm:range}
Fix $T$ with $T^s=0$, and let $f=\rk T^{s-1}$, the number of
Jordan blocks of length $s$. As $N$ varies with $NT=TN$ and
$N^r=0$, the possible values of $D(N,T)$ are exactly the integers
from zero to
\[
 \begin{cases}
  \lfloor f/2\rfloor,& r=s=2,\\
  f,&\text{otherwise}.
 \end{cases}
\]
Consequently, allowing both actions to vary on a fixed space of
dimension $n$, the respective maxima are $\lfloor n/4\rfloor$
and $\lfloor n/s\rfloor$.
\end{theorem}

Equivalently, the relevant statistic of the fixed $kQ$-module is
the multiplicity of its free indecomposable summand:
$kQ\simeq k[t]/(t^s)$ with $t=y-1$. In particular if that
multiplicity vanishes, every invariant class lifts, for every
commuting $P$-action. Whenever the upper endpoint in Theorem~\ref{thm:range} is
positive, the other action matters: taking $N=0$ always gives zero defect.

\paragraph{Relation to standard results.}
The five-term sequence of Hochschild and Serre \cite{HS}
identifies the cokernel with the image of transgression in
$H^2(Q,M^P)$, or equivalently the kernel of inflation from this
group. The explicit transgression formulation in \cite[Section
10.2]{DHW} and the resolutions in \cite[Section 1]{DP} give
standard approaches to the cocycle calculation below. In particular
we do not claim a new transgression formula. Even for a split
extension, a splitting of groups need not yield a lift of invariant
classes with these coefficients. The Klein four modules themselves
are classical; see \cite[Theorem 2.1]{CM}. The question here is
extremal and relative to a \emph{specified factor action}, rather
than classification of all modules. We give direct arguments and
make no claim of priority.

\section{A quotient that records the missing classes}
Write $K=\ker N^{r-1}$ and $L=\ker T^{s-1}$. In expressions such as
$TK$, the second symbol denotes a subspace, and the first denotes
its image under the indicated operator.

\begin{lemma}\label{lem:quot}
There is an isomorphism of vector spaces
\begin{equation}\label{eq:quot}
 \operatorname{coker}(\res)\simeq
 \frac{TK\cap NM}{TK\cap NL}.
\end{equation}
In particular,
\begin{equation}\label{eq:loss}
 D(N,T)=f-\dim T^{s-1}(\ker N)
       -\codim_{NM}\big(NL+(TK\cap NM)\big).
\end{equation}
\end{lemma}
\begin{proof}
For a crossed homomorphism $z$, use the convention
$z(gh)=z(g)+g z(h)$. Its values $u=z(x)$ and $v=z(y)$ satisfy
\begin{equation}\label{eq:pair}
 u\in K,\qquad v\in L,\qquad Tu=Nv.
\end{equation}
Indeed the norm polynomial of a cyclic group of order $r$ at
$1+N$ is $N^{r-1}$, by the polynomial identity
$((1+X)^r-1)/X=X^{r-1}$ in $k[X]$, and likewise for $s$.
The last equation expresses commutativity. Conversely these three
conditions suffice: the affine maps $w\mapsto xw+u$ and
$w\mapsto yw+v$ commute and have $r$th and $s$th powers the
identity, so the translation part of this affine action is the
required cocycle.

Locally $H^1(P,M)=K/NM$. A class represented by $u\in K$ is fixed
precisely when $Tu\in NM$. On these fixed classes take the map
\[
 [u]\longmapsto Tu+NL\quad\text{in } NM/NL.
\]
This is well defined: adding $Nw$ changes $Tu$ by $NTw$, and
$Tw\in L$. By \eqref{eq:pair} the kernel is exactly the image of
restriction. Its image is $(NL+(TK\cap NM))/NL$, giving
\eqref{eq:quot}. The intersection in the denominator is essential:
for $T=0$ and $N\ne0$ one has $TK=0$ but $NL=NM\ne0$.

Finally $NM/NL\simeq M/(L+\ker N)$ via $N$, of dimension
$f-\dim T^{s-1}(\ker N)$. Subtracting the codimension of the
displayed image proves \eqref{eq:loss}.
\end{proof}

Thus $D=f$ if and only if
\begin{equation}\label{eq:eq}
 \ker N\subseteq L,\qquad NM\subseteq TK+NL .
\end{equation}
For the second condition, an element of $NM$ written as a sum
from $TK$ and $NL$ automatically has its first term in $NM$.
Outside the exceptional case, \eqref{eq:eq} characterizes
maximal defect for the fixed action. In all cases the defect adds
under direct sums by \eqref{eq:quot}.

\section{Independent chains and constructions}
Let $d=D(N,T)$. Choose $u_i\in K$ and $v_i\in M$ for $1\le i\le d$
so that $Tu_i=Nv_i$ represent a basis of \eqref{eq:quot}. Equivalently
their images in $NM/NL$ are a basis of the obstruction image.

\begin{lemma}\label{lem:chains}
The $sd$ vectors $T^jv_i$ with $0\le j<s$ are independent.
If $r=s=2$, the $4d$ vectors $u_i,v_i,Tu_i,Tv_i$ are independent
and span a submodule which is a direct sum of $d$ four-dimensional
blocks.
\end{lemma}
\begin{proof}
If $\sum a_iT^{s-1}v_i=0$, then $\sum a_iv_i\in L$, so
$\sum a_iTu_i\in NL$, forcing all $a_i=0$. Thus the tops
$T^{s-1}v_i$ are independent. In a putative nonzero relation
among the chains, apply $T^{s-1-j}$ where $j$ is the smallest
exponent with a nonzero coefficient. This contradicts top
independence.

Now let $r=s=2$. If $w=\sum(a_i u_i+b_i v_i)$ satisfies $Tw=0$,
then $w\in L$ and $Nw=\sum b_iTu_i\in NL$ because $Nu_i=0$.
Hence every $b_i$ vanishes, then so does every $a_i$ since the
$Tu_i$ are independent. Thus $Tu_i,Tv_i$ together are independent.
Applying $T$ once to a relation among all $4d$ vectors now proves
the assertion because $T^2=0$. Each block is stable under $T$ and
$N$: besides $Nv_i=Tu_i$, the other three basis vectors are
killed by $N$ by commutation and square-zero relations.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:range}]
The preceding proof gives $d\le f$ and, for $r=s=2$, $2d\le\rk T=f$.
It remains to realize each allowed $d$ while keeping $T$ unchanged.
Choose a Jordan basis for this nilpotent operator over $k$.

\emph{Case $s\ge3$.} On a selected length-$s$ block generated by $v$
take $N=T^{s-1}$ and $u=T^{s-2}v$. Then $N^2=0$, $Nu=0$
since $2s-3\ge s$, and $Tu=Nv\ne0$ while $NL=0$ on this block.
Thus this choice contributes exactly one.

\emph{Case $s=2$, $r>2$.} On a selected block generated by $v$
take $N=T$, $u=v$. Here $N^{r-1}=0$ and again $Tu=Nv\ne0$,
$NL=0$ on the block.

\emph{Case $r=s=2$.} Pair two full blocks with generators $u,v$.
Set $Nv=Tu$ and let $N$ kill $u,Tu,Tv$. The operators commute,
$NL=0$ on the pair, and $Tu$ gives one missing dimension.

Use the corresponding construction $d$ times and set $N=0$
on all unused blocks. This proves the fixed-action statement.
Finally $f\le\lfloor n/s\rfloor$, with equality possible by using
full blocks and a trivial remainder. This proves the dimension
statement as well.
\end{proof}

\section{Rigidity at full dimension}
The bounds carry different structural information in the two
cases. Module isomorphisms here respect the specified generators;
we do not additionally divide out by automorphisms of the group.

\begin{proposition}\label{prop:rigidity}
If $r=s=2$ and $n=4d$ with $D=d$, the module is the direct sum
of $d$ copies of the four-dimensional block in the proof above.
In the other cases let $n=sd$ and $d\ge1$. Then $D=d$ if and
only if one can write
\[
 A=k[t]/(t^s),\qquad M=A^d,\qquad T=t,\qquad N=tB
 \quad\text{for } B\in\operatorname{Mat}_d(A)
\]
with
\begin{equation}\label{eq:ring}
 \ker(tB)\subseteq tM,\qquad t^{r-1} B^r=0 .
\end{equation}
In particular, for $s=2$ and $r>2$ the full-dimensional extremizers
are parametrized by the similarity classes in $\mathrm{GL}_d(k)$.
\end{proposition}
\begin{proof}
The first assertion follows from Lemma~\ref{lem:chains}: the
independent blocks exhaust the space. Without the dimension
equality the proof only produces a submodule, not necessarily
a direct summand.

In the other cases $D=d$ forces $f=d$, hence every $T$-block has
length $s$. This gives $M=A^d$ and $L=tM$. Commutation makes $N$
an $A$-linear operator. As $NL=TNM\subseteq TK$, condition
\eqref{eq:eq} now reads $\ker N\subseteq tM$ and $NM\subseteq tK$.
In particular $N=tB$ for some $B$. Since $\ker t=t^{s-1}M$
is then killed by $N$, we have $\ker t\subseteq K$. It follows
that $tBM\subseteq tK$ is equivalent to $BM\subseteq K$, which
is precisely the second relation in \eqref{eq:ring}. Conversely,
\eqref{eq:ring} implies $N^r=0$ and the two conditions just
derived, hence $D=d$.

For $s=2$, $r>2$, write $N=tB_0$ with a unique constant matrix
$B_0$. The second relation is automatic and the first says that
$B_0$ is invertible. Every $A$-linear isomorphism conjugating
$tB_0$ to $tB'_0$ reduces modulo $t$ to a similarity of $B_0$
and $B'_0$. Conversely a constant change of basis suffices.
\end{proof}

For $s\ge3$, the family $N=t^{s-1}B_0$ with $B_0\in
\mathrm{GL}_d(k)$ also gives extremizers, since $\ker N=tM$
and $N$ kills $NM$; directly $t^{r-1}(t^{s-2}B_0)^r=0$.
The same reduction argument recovers the similarity class of
$B_0$. This exhibits a family, not a classification by constant
matrices for general $s$.

\paragraph{The first example.}
For two involutions take a basis $e_1,e_2,e_3,e_4$ and set
\[
 Ne_2=e_1,\qquad Te_2=e_3,\qquad Te_4=e_1,
\]
with all other images zero. Then $H^1(P,M)$ has basis
$[e_3],[e_4]$, both fixed. The first lifts with $v=0$; the
second would require $Nv=e_1$ and $Tv=0$, which are incompatible.
This is the exceptional block with $u=e_4,v=e_2$. In particular,
group splitting alone is not a substitute for the invertibility
of the index in the usual transfer argument.

\paragraph{Verification and scope.}
The accompanying Lean file verifies the linear independence
arguments of Lemma~\ref{lem:chains} for finite coefficient arrays
under explicit relation hypotheses. It does not formalize the
cohomological identification, Jordan structure or the complete
theorems. A finite program compares the quotient calculation with
cocycle equations and, in selected examples, full cochain matrices.
These checks do not replace the general proofs. We treat only
degree one for two cyclic $p$-groups and finite-dimensional
coefficients over a field of characteristic $p$.

\paragraph{Method and reproducibility.}
OpenAI language models were used to develop arguments, draft the text,
search for references, perform independent AI checks and prepare the
Lean and Python tests. The
\href{https://github.com/JA20261201/MATH/tree/8afc857398dc448da90f360926541d77b09160c5/publications/2027-01-02/groups/FixedAction}{versioned verification package}
contains the scripts, Lean sources, test commands and expected output.
Its reference manuscript has the same mathematical text; this edition
adds the contributor name and this paragraph. Neither the finite checks
nor the selected formal proofs certify the full paper.

\end{document}